\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=0.9in]{geometry}
\usepackage{fancyvrb}
\usepackage{xurl}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\let\origunderscore\_
\renewcommand{\_}{\origunderscore\allowbreak}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\lb}{\hskip0pt}
\newcommand{\Ctwo}{C_2}
\newcommand{\Ftwo}{\mathbb{F}_2}
\newcommand{\Ztwo}{\mathbb{Z}_2}
\hypersetup{pdftitle={Nonflexible C-loops with elementary abelian 2-group nucleus: a characterization answering Problem 5.8 of Kinyon, Phillips, and Vojtěchovský},pdfauthor={Yufeng Liu}}

\begin{document}

\title{Nonflexible $C$-loops with elementary abelian
$2$-group nucleus: a characterization answering
Problem~5.8 of Kinyon, Phillips, and Vojt\v{e}chovsk\'y}
\author{Yufeng Liu\\
Hokkaido University\\
\texttt{0009-0006-8032-7848}}
\date{Version 2, 20 December 2026}

\maketitle

\begin{abstract}
Kinyon, Phillips, and Vojt\v{e}chovsk\'y \cite{kpv} asked, as
Problem~5.8, which pairs of an abelian group $K$ and a Steiner loop
$Q$ admit a nonflexible $C$-loop with nucleus $K$ and quotient
$C/K=Q$. Their Theorem~5.7 settles every case except the one where
$K$ is an elementary abelian $2$-group. For that remaining case we
prove a characterization: with $|K|>2$ and $|Q|>2$, a nonflexible
$C$-loop $D$ with $N(D)\cong K$ and $D/N(D)\cong Q$ exists if and
only if there is a nonzero homomorphism $h:Q\to\Ctwo$. The proof is
given for arbitrary, possibly infinite, $K$ and $Q$, and the
characterization is formalized in Lean~4 (the elementary abelian
$2$-group case only; Theorem~5.7 of \cite{kpv} and the coincidence
of the three nuclei of a $C$-loop remain cited results). Combined
with Theorem~5.7 of \cite{kpv}, the criterion completes the answer
to Problem~5.8. As consequences we recover Lemma~5.9 (the Klein
quotient carries a nonzero character) and Corollary~5.10 of
\cite{kpv} (a simple Steiner loop with more than two elements
carries none).
\end{abstract}

\section{Introduction}

A \emph{loop} is a quasigroup with a two-sided identity; we write
the identity of a loop $D$ as $1$. A loop $D$ is a \emph{$C$-loop}
if it satisfies the $C$-identity
\[
x(y(yz))=((xy)y)z\qquad(x,y,z\in D),
\]
and it is \emph{flexible} if $x(yx)=(xy)x$ for all $x,y\in D$.
The \emph{left nucleus} $N_\lambda(D)$ consists of the elements
$a$ with $(ax)y=a(xy)$ for all $x,y$; the middle nucleus
$N_\mu(D)$ and the right nucleus $N_\rho(D)$ are defined
analogously, and the \emph{nucleus} is $N(D)=N_\lambda(D)\cap
N_\mu(D)\cap N_\rho(D)$. A \emph{Steiner loop} is a commutative
loop $Q$ with $x^2=e$ and $x(xy)=y$ for all $x,y$. To obtain one
from a Steiner quasigroup, adjoin an identity and reset every
square to that identity. We write $e$ for
the identity of $Q$, $\Ctwo$ for the two-element group, and say
that an abelian group $K$ is an \emph{elementary abelian
$2$-group} if $a+a=0$ for every $a\in K$ (written additively).

Problem~5.8 of Kinyon, Phillips, and Vojt\v{e}chovsk\'y \cite{kpv}
reads, verbatim:

\begin{quote}
\fbox{\parbox{0.84\textwidth}{\emph{Problem 5.8.} For which
abelian groups $K$ and Steiner loops $Q$ does there exist a
nonflexible $C$-loop $C$ with nucleus $K$ and $C/K=Q$?}}
\end{quote}

We first recall what \cite{kpv} already settled. Their
Theorem~5.7 states that a nonflexible $C$-loop $C$ with center
$K$ and Steiner factor $C/K=Q$ exists if and only if $Q$ is a
Steiner loop with $|Q|>2$ and $K$ is not an elementary abelian
$2$-group; moreover one may demand $Z(C)=N(C)$. Two exclusions
reduce Problem~5.8 to a residual case. First, Corollary~5.3 of
\cite{kpv} says that a $C$-loop with nucleus of order $2$ is
flexible. If $|K|=1$, then $C\cong Q$ is commutative and hence
flexible. Thus $|K|>2$ is necessary. Second,
Lemma~2.9 of Phillips and Vojt\v{e}chovsk\'y \cite{pv} says that
there is no $C$-loop with nucleus of index $2$, so $|Q|=2$ is
impossible, and $|Q|=1$ again gives an associative loop. The
paper states the residue explicitly: \emph{``the only situation
that remains to be considered is: $K$ an elementary abelian
$2$-group of order greater than $2$, and $Q$ a Steiner loop of
order greater than $2$''} \cite[Section~5.1]{kpv}. Finite and infinite
groups and loops alike are allowed; nothing in the problem
statement restricts the orders. In the residual case \cite{kpv}
proved two further facts: Lemma~5.9 constructs, for $K$ an
elementary abelian $2$-group with $|K|>2$ and $Q$ the Klein
four-group (which as a loop is the Steiner loop
$\Ztwo^2$), a nonflexible $C$-loop with $N(C)=K$ and $C/K=Q$;
and Corollary~5.10 shows that if $K$ is an elementary abelian
$2$-group and $Q$ a simple Steiner loop, then no nonflexible
$C$-loop with nucleus $K$ and $C/K=Q$ exists (its proof uses
their Lemma~3.3). Just before Corollary~5.10 the authors write
\emph{``We have not been able to fully answer
Problem~5.8.''} \cite[Section~5.1]{kpv}. This note answers the
problem in the residual case.

Our main result is the following characterization. We identify
$K$ with its image in $D$ where convenient.

\begin{theorem}\label{thm:main}
Let $K$ be an elementary abelian $2$-group with $|K|>2$ and let
$Q$ be a Steiner loop with $|Q|>2$ (finite or infinite). The
following are equivalent:
\begin{enumerate}
\item[(i)] there exists a nonflexible $C$-loop $D$ with
$N(D)\cong K$ and $D/N(D)\cong Q$;
\item[(ii)] there exists a nonzero homomorphism
$h:Q\to\Ctwo$.
\end{enumerate}
\end{theorem}

Combined with Theorem~5.7 of \cite{kpv}, the two theorems give
the complete answer to Problem~5.8: writing $K$ for an arbitrary
abelian group, a nonflexible $C$-loop with nucleus $K$ and
Steiner quotient $Q$ exists if and only if $|K|>2$, $|Q|>2$, and
either $K$ is not an elementary abelian $2$-group, or $K$ is an
elementary abelian $2$-group and $Q$ admits a nonzero
homomorphism to $\Ctwo$. Only the second alternative is proved
and formalized in this note; Theorem~5.7 is cited, not
reproved, and the fact that the three nuclei of a $C$-loop
coincide, used to pass between $N(D)$ and the individual nuclei
in the quoted statements, is Corollary~2.5 of \cite{pv}, also
cited and not formalized here. Section~2 proves
$(i)\Rightarrow(ii)$ and Section~3 proves
$(ii)\Rightarrow(i)$, both for arbitrary $K$ and $Q$.
Section~4 derives Lemma~5.9 and Corollary~5.10 of \cite{kpv}
from Theorem~\ref{thm:main} and describes a formalized example
of order $32$. Section~5 records the Lean~4 formalization and
its exact scope.

We use the extension formalism of \cite{kpv} for a Steiner loop $Q$
and an abelian group $K$ (written additively, with identity $0$). Given a
homomorphism $\varphi:Q\to\operatorname{Aut}(K)$ and a map
$f:Q\times Q\to K$ with $f(e,y)=f(x,e)=0$ for all $x,y$, the
loop $K\,{}_\varphi\!f\,Q$ on the set $Q\times K$ has
multiplication
\begin{equation}\label{eq:mul}
(x,a)(y,b)=(xy,\ a+\varphi_x(b)+f(x,y)),
\end{equation}
where $xy$ is the product in $Q$. For a Steiner loop $Q$ the pair
$(\varphi,f)$ is a \emph{$C$-factor set} if additionally
\begin{equation}\label{eq:cfactor}
\varphi_x\varphi_y(f(y,z))+\varphi_x(f(y,yz))
= f(x,y)+f(xy,y)\qquad(x,y,z\in Q),
\end{equation}
since the extra terms $f(x,y(yz))$ and $f((xy)y,z)$ in the general
$C$-factor set identity of \cite{kpv} both equal $f(x,z)$ and cancel.
By Proposition~2.2 and Theorem~2.4 of \cite{kpv}, these factor
sets give, up to isomorphism, precisely the $C$-loop extensions
with abelian kernel $K$ contained in the nucleus and quotient $Q$.
The projection $(x,a)\mapsto x$ is a surjective homomorphism with kernel
$\{(e,a):a\in K\}$; and $K$ is central in $D$ if and only if
$\varphi$ is trivial (Lemma~3.1 of \cite{kpv}). Both directions
of Theorem~\ref{thm:main} are proved directly below, without
assuming these cited results as axioms.

\section{Necessity: a realized pair yields a character}

Assume (i): let $D$ be a nonflexible $C$-loop, let
$\pi:D\to Q$ be a surjective homomorphism with kernel $N(D)$, and
identify $K$ with $\{a\in D:\pi(a)=e\}$, an elementary abelian
$2$-group with $|K|>2$; write $N=N_\lambda(D)=N_\mu(D)=N_\rho(D)$
for the common nucleus (the three coincide by Corollary~2.5 of
\cite{pv}). We produce a nonzero homomorphism
$h:Q\to\Ctwo$; no finiteness is used anywhere.

For $X\in D$, both $L_X:a\mapsto Xa$ and $R_X:k\mapsto kX$
restrict to bijections from $K$ onto $\pi^{-1}(\pi(X))$.
Indeed, both translations are bijective on $D$, and
$\pi(Xa)=\pi(X)$ iff $\pi(a)=e$, while $\pi(kX)=\pi(X)$ iff
$\pi(k)=e$, by cancellation in $Q$. Thus $T_X=R_X^{-1}L_X$
restricts to a bijection of $K$ satisfying $Xa=T_X(a)X$.
Writing products in $K$ multiplicatively, the nucleus laws give
\[
X(ab)=(Xa)b=(T_X(a)X)b=T_X(a)(Xb)=T_X(a)T_X(b)\,X,
\]
\[
(XY)a=X(Ya)=X(T_Y(a)Y)=(XT_Y(a))Y=T_X(T_Y(a))(XY),
\]
so $T_X$ is an automorphism of $K$ and $T_{XY}=T_X\circ T_Y$.
If $k\in K$ then $T_k=\mathrm{id}_K$, and if $\pi(X')=\pi(X)$
then $X'=kX$ for some $k\in K$ by the fiber bijection above,
whence $T_{X'}=T_X$; thus $T$ descends to a
homomorphism $\varphi:Q\to\operatorname{Aut}(K)$ with
$Xa=\varphi_{\pi(X)}(a)\,X$.

If $\varphi$ were trivial, every $a\in K$ would commute with
every $X\in D$. For $X,Y\in D$ we then have $\pi(YX)=\pi(XY)$
($Q$ is commutative), so $YX=k(XY)$ for some $k\in K$, and left-multiplying by $k$
(using $k\in N$ and $k^2=1$) gives $XY=k(YX)$. Putting one
factor equal to $1$ in the $C$-identity yields the two
alternative laws, and
\[
X(YX)=k(X(XY))=k\bigl((XX)Y\bigr)=k\bigl(Y(XX)\bigr)
=k\bigl((YX)X\bigr)=(XY)X,
\]
using $XX\in K$ (squares lie in the nucleus, and here
$\pi(XX)=e$) and the nucleus laws; hence $D$ would be
flexible, contradicting the hypothesis. Thus $\varphi$ is
nontrivial. For comparison, Corollary~5.4 of \cite{kpv} gives
flexibility for trivial action precisely when $2f(x,y)=2f(y,x)$
for all $x,y$, automatic here.

Let $H=\operatorname{Im}(\varphi)\leq\operatorname{Aut}(K)$.
Since $Q$ is a Steiner loop, $\varphi_e=1$ (it is an idempotent
in a group), every $\varphi_x$ satisfies
$\varphi_x^2=\varphi_{x^2}=\varphi_e=1$, and
$\varphi_x\varphi_y=\varphi_{xy}=\varphi_{yx}
=\varphi_y\varphi_x$; hence $H$ is a nontrivial elementary
abelian $2$-group, not necessarily finite. Regard $H$ as an
$\Ftwo$-vector space. Extending any nonzero element of $H$ to an
$\Ftwo$-basis of $H$ and taking the corresponding
coordinate functional $\lambda:H\to\Ftwo$ (a group homomorphism,
since it is $\Ftwo$-linear on $H$) gives a nonzero homomorphism $Q\to
\Ctwo$ by $h=\lambda\circ\varphi$, with $h(e)=0$. This is (ii),
and necessity is proved \qed

\section{Sufficiency: a character yields a realization}

Assume (ii): let $K$ be an elementary abelian $2$-group with
$|K|>2$ (written additively, $0$ its identity), $Q$ a Steiner
loop with $|Q|>2$, $e$ its identity, and $0\neq h:Q\to\Ctwo$ a
homomorphism, where $\Ctwo=\{0,1\}$ under addition mod~$2$.
Elements with $h(x)=0$ are called \emph{even} and those with
$h(x)=1$ \emph{odd}; $h(e)=0$. We build $D$ in the form
\eqref{eq:mul} on $Q\times K$ (proved below to be a loop with
nucleus exactly $\{(e,a)\}$ and quotient $Q$).

\paragraph{The action.} Choose two distinct nonzero elements
$A,B\in K$; they are $\Ftwo$-linearly independent, so
extend $\{A,B\}$ to an $\Ftwo$-basis of $K$ and let
$P\in\operatorname{Aut}(K)$ swap $A$ and $B$ and fix every other
basis vector. Then $P$ is an additive involution with $P(A)=B$
and $P(B)=A$. Put $\varphi_x=P^{h(x)}$: so $\varphi_e=\mathrm{id}$,
each $\varphi_x$ is additive and self-inverse, and
$\varphi_{xy}=\varphi_x\circ\varphi_y$.

\paragraph{Blocks and the factor set.} For distinct
nonidentity $x,y$, the third point $xy$ differs from $e,x,y$,
and $\{x,y,xy\}$ is a \emph{block}: each of the three points is
the product of the other two. Since $h(x)+h(y)+h(xy)=0$ in
$\Ctwo$, every block is either all even or mixed (one even point
$u$ and two odd points $v,w$). Fix an arbitrary total order
$<$ on $Q$ (possible for every set). Define $f:Q\times
Q\to K$ as follows: $f(e,y)=f(x,e)=0$; for nonidentity $x$,
$f(x,x)=A$ if $x$ is even and $f(x,x)=0$ if $x$ is odd (write
$d_x=f(x,x)$; note $\varphi_x(d_x)=d_x$ for every $x$, since
$\varphi_x=\mathrm{id}$ at even points and $d_x=0$ at odd
points); on an all-even block, orient the three edges by the
increasing cyclic order $p<q<r$: $f(p,q)=f(q,r)=f(r,p)=A$ and
$f(q,p)=f(r,q)=f(p,r)=0$; on a mixed block with even point $u$
and odd points labeled so that $v<w$, put
\[
\begin{array}{c|ccc}
f & u & v & w\\ \hline
u & d_u=A & 0 & A\\
v & B & d_v=0 & A\\
w & 0 & 0 & d_w=0
\end{array}
\]
Every ordered pair of distinct nonidentity points lies in
exactly one block, so these prescriptions define a single
global function $f$; the unit row and column and the diagonal
are shared by all blocks.

\paragraph{Two binary identities.} We claim
\begin{align}
f(x,y)+f(xy,y)&=\varphi_x(d_y),
\label{eq:I1}\\
\varphi_y(f(y,z))+f(y,yz)&=d_y,
\label{eq:I2}
\end{align}
for all $x,y,z\in Q$. For $y=e$ both sides are $0$. Let
$y\neq e$. In \eqref{eq:I1}, $x=e$ gives $0+d_y=d_y$, and
$x=y$ gives $d_y+0=\varphi_y(d_y)$; in \eqref{eq:I2}, $z=e$
gives $0+d_y=d_y$, and $z=y$ gives
$\varphi_y(d_y)+0=d_y$. It remains to treat the case where
$x,xy$ (resp.\ $z,yz$) are the two other points of the block
through $y$. On an all-even block every row and every column
contains exactly one $A$ and one $0$ among the two other
points, and $\varphi_x=\mathrm{id}$, so both sides of both
identities equal $A$. On a mixed block $\{u,v,w\}$, commutativity
of addition reduces \eqref{eq:I1} to a column sum and
\eqref{eq:I2} to a row sum (the action applies only to the
first term of \eqref{eq:I2}): for $y=u$ the column sum is
$B+0=B=P(A)$; for $y=v$ it is $0+0=0$; for $y=w$ it is
$A+A=0$; and for \eqref{eq:I2}, $y=u$ gives $0+A=A$ in either
order; $y=v$ gives $P(B)+A=A+A=0$ and $P(A)+B=B+B=0$; $y=w$
gives $P(0)+0=0$ in either order. This verifies
\eqref{eq:I1}--\eqref{eq:I2}.

\paragraph{The loop and the $C$-identity.} Put
$D=Q\times K$ with multiplication \eqref{eq:mul} and identity
$(e,0)$ (using $f(e,x)=f(x,e)=0$ and $\varphi_e=\mathrm{id}$).
Fixing the left factor $(x,a)$, the equation
$(x,a)(y,b)=(t,c)$ has the unique solution $y=xt$,
$b=\varphi_x^{-1}(c-a-f(x,y))$; fixing the right factor, the
unique solution is $x=ty$, $a=c-\varphi_x(b)-f(x,y)$. Both
translations are bijective by explicit formulas, with no
finiteness argument. Let $X=(x,a)$, $Y=(y,b)$, $Z=(z,c)$.
In $X(Y(YZ))$ and in $((XY)Y)Z$ the quotient coordinate is $xz$
in both cases (since $Q$ is Steiner, $x(y(yz))=(xy\cdot y)z=xz$),
and a direct expansion shows that both fiber coordinates equal
$a+\varphi_x(b)+\varphi_x\varphi_y(b)+\varphi_x(c)+f(x,z)$
plus, respectively,
\[
\varphi_x\bigl(\varphi_y(f(y,z))+f(y,yz)\bigr)
\qquad\text{and}\qquad
f(x,y)+f(xy,y).
\]
By \eqref{eq:I2} the first of these is $\varphi_x(d_y)$, and by
\eqref{eq:I1} so is the second; hence $D$ satisfies the
$C$-identity. (This is the reduction to \eqref{eq:cfactor} of
\cite{kpv}.) The projection $\pi(x,a)=x$ is a surjective
homomorphism $D\to Q$ with kernel $\{(e,a):a\in K\}$.

\paragraph{The nucleus contains $K$.} Write $i(k)=(e,k)$.
Then $i$ is injective, $i(0)=(e,0)$, and
$i(k)i(k')=i(k+k')$. For $X=(x,a)$, $Y=(y,b)$ put
$s=a+\varphi_x(b)+f(x,y)$. Inserting $i(k)$ in each of the
three positions gives, using $f(e,\cdot)=f(\cdot,e)=0$,
$\varphi_e=\mathrm{id}$, and $\varphi_{xy}=\varphi_x\varphi_y$:
\[
(i(k)X)Y=i(k)(XY),\quad
(X\,i(k))Y=X(i(k)Y),\quad
(XY)i(k)=X(Y\,i(k)),
\]
with fiber coordinates $k+s$, $s+\varphi_x(k)$, and
$s+\varphi_{xy}(k)$ on both sides of each identity.
Hence $i(K)$ lies in each of the three nuclei.

\paragraph{Flexibility fails.} For $X=(x,a)$, $Y=(y,b)$ the
two sides of flexibility $X(YX)=(XY)X$ have quotient coordinate
$y$ and share the fiber term $a+\varphi_x(b)+\varphi_x\varphi_y(a)$;
flexibility at $(X,Y)$ is therefore equivalent to
$L(x,y)=R(x,y)$, where
\[
L(x,y)=\varphi_x(f(y,x))+f(x,xy),\qquad
R(x,y)=f(x,y)+f(xy,x),
\]
independently of $a,b$. On a mixed block $\{u,v,w\}$ as above,
the four ordered even--odd pairs give
\[
\begin{array}{c|c|c}
(x,y) & L & R\\ \hline
(u,v) & B+A & 0\\
(v,u) & A   & B\\
(u,w) & 0   & A+B\\
(w,u) & B   & A
\end{array}
\]
and every difference is $A+B\neq0$ (since $A\neq B$ in an
exponent-two group). Hence flexibility fails at both
$(X,Y)$ and $(Y,X)$ for any even--odd pair $X,Y$ in one mixed
block, for all fiber coordinates.

\paragraph{Every outer fiber is excluded from all nuclei.}
Let $x\neq e$. If $x$ is even, choose any odd partner, possible
since $h\neq0$. If $x$ is odd, choose $s\notin\{e,x\}$, possible
since $|Q|>2$. Both $s$ and $xs$ are nonidentity and exactly one
is even; take that one as the partner. In either case the two
distinct nonidentity points determine a mixed block. Take $Y$ over
the partner and $X$ over $x$.
The two failures above give $X(YX)\neq(XY)X$ and
$Y(XY)\neq(YX)Y$. The first excludes $X$ from the left and
right nuclei (the other two arguments are $(Y,X)$ and $(X,Y)$,
respectively), and the second excludes $X$ from the middle
nucleus. Hence no element outside $i(K)$ lies in any nucleus,
and
\[
N_\lambda(D)=N_\mu(D)=N_\rho(D)=i(K)\cong K,\qquad
D/N(D)\cong Q,
\]
so $N(D)\cong K$ and $D$ is nonflexible. This proves
$(ii)\Rightarrow(i)$, and with Section~2 completes
Theorem~\ref{thm:main}. \qed

\section{Consequences and an explicit example}

\paragraph{The Klein quotient.} Lemma~5.9 of \cite{kpv} is
immediate: the Klein four-group $\Ztwo^2$ (as a Steiner loop
under addition) admits the nonzero homomorphism given by the
first coordinate, so Theorem~\ref{thm:main} yields a
nonflexible $C$-loop with any prescribed elementary abelian
$2$-group $K$, $|K|>2$, as nucleus and quotient $\Ztwo^2$ ---
the same conclusion as Lemma~5.9, with a construction that
covers all $|K|>2$ at once.

\paragraph{Simple quotients.} Corollary~5.10 of \cite{kpv}
also follows. Let $Q$ be a simple Steiner loop with $|Q|>2$
and suppose $0\neq h:Q\to\Ctwo$. Then $\ker h$ is a proper
subloop of $Q$, and nontrivial: pick an odd point $o$ and a
point $s\notin\{e,o\}$ (possible since $|Q|>2$); then $s$ and
$os$ are both nonidentity, and exactly one of them is even, so
$\ker h$ contains a nonidentity element. Moreover
$\ker h$ is normal: it is the kernel of a homomorphism to a
group. This contradicts simplicity. Hence no nonzero
$h$ exists, and by Theorem~\ref{thm:main} no nonflexible
$C$-loop with elementary abelian $2$-group nucleus has
simple Steiner quotient $Q$, as in Corollary~5.10.

\paragraph{An order-$32$ example.} Taking $K=\Ztwo^2$ and
$Q=\Ztwo^3$ (the order-$8$ Steiner loop of the Fano plane)
gives a loop $D$ of order $32$ on $\mathrm{Fin}\,8\times
(\Ztwo\times\Ztwo)$ with multiplication
$(x,a)(y,b)=(xy,\,a+P^{h(x)}b+f(x,y))$, where $xy$ is bitwise XOR on
$\mathrm{Fin}\,8$, $P$ swaps the coordinates of $K$,
$h(x)=x\bmod 2$ is parity, $A=(1,0)$, $B=(0,1)$, and $f$ is the block recipe
of Section~3 with the natural order on $\mathrm{Fin}\,8$
(forward edges of all-even triples carry $A$;
on a mixed triple $\{u,v,w\}$ with $u$ even and $v<w$ odd,
$f(u,w)=f(v,w)=A$ and $f(v,u)=B$, other off-diagonal values $0$). In
{\tt Proofs/CLoop\_Problem58.lean},
{\tt CLoop58.cloop\_problem58\_example} proves the identity and
both cancellation laws, the $C$-identity, nonflexibility, the
three nucleus tests with common locus $\{(0,a)\}$, normality of
$K$ in $D$ ({\tt normalK}), the projection product and kernel laws, the square, commutativity
and Steiner laws on $Q$, and nonzero additivity of $h$.
Finiteness turns cancellation into bijectivity; the projection is
onto since $x$ lifts to $(x,0)$, so the quotient is isomorphic to $Q$.

\section{Lean 4 formalization}

\sloppy
The characterization of Theorem~\ref{thm:main} is formalized in
Lean~4 in the public repository
\url{https://github.com/wray-lee/oeis-conjectures-lean} at the
immutable commit
{\tt 80124dade\lb{}9a24c80c0cda271b1f015777bc510ab}
(the order-$32$ example was first pushed at commit
{\tt deaa02d2\lb{}d58c84de0ece7f12b851513421886dc0} and is present in
the same tree). In namespace {\tt CLoop58.Criterion}, the following
ASCII transcription gives {\tt Target} from
{\tt Proofs/CLoop58CriterionCore.lean} and the statement of
{\tt criterion} from {\tt Proofs/CLoop58Criterion.lean}.

\noindent\begin{minipage}{\linewidth}
\begin{Verbatim}[fontsize=\small]
def Target (K : Type u) [AddCommGroup K] (e : Q) (q : Q -> Q -> Q) : Prop :=
  (forall a : K, a + a = 0) -> MoreThanTwo (0 : K) -> Steiner e q ->
    MoreThanTwo e -> (Realized K e q <-> HasCharacter e q)

theorem criterion {Q : Type v} (K : Type u) [AddCommGroup K]
    (e : Q) (q : Q -> Q -> Q) : Target K e q
\end{Verbatim}
\end{minipage}

Here {\tt Steiner e q} is the structure with fields {\tt unit},
{\tt comm}, {\tt square}, {\tt alt} stating that $q\,e\,x=x$
(the right unit follows by commutativity), $q$ is commutative, $q\,x\,x=e$,
and $q\,x\,(q\,x\,y)=y$; {\tt MoreThanTwo e} requires two
distinct nonidentity elements; and {\tt HasCharacter e q}
states that there is $h:Q\to\mathrm{Bool}$ with $h\,e=\mathrm{false}$,
some $h\,x=\mathrm{true}$, and $h(q\,x\,y)$ equal to the xor of
$h\,x$ and $h\,y$ (so $\mathrm{Bool}$ encodes $\Ctwo$ with
$\mathrm{false}$ as $0$). These are informal descriptions of
the literal definitions; the criterion theorem above is the
formalized claim.

The scope boundary is the following. {\tt Realized K e q}
quantifies over $D:\mathrm{Type}\ (\max\ u\ v)$ and requires,
literally, a loop structure on $D$ (two-sided identity $d$,
multiplication $m$ with bijective translations, the $C$-identity,
and an explicit nonflexibility witness $\exists x\,y,\neg\mathrm{FlexAt}$),
an injective additive embedding $i:K\to D$ with $i\,0=d$ and a surjective
$\pi:D\to Q$ with $\pi\,d=e$ and $\pi$ a homomorphism to
$(Q,q)$, the kernel condition $\pi x=e\leftrightarrow\exists
a,\,i\,a=x$, and for all $x\in D$ the three separate conditions
$\mathrm{LeftN}(m,x)\leftrightarrow(\pi x=e)$,
$\mathrm{MiddleN}(m,x)\leftrightarrow(\pi x=e)$,
$\mathrm{RightN}(m,x)\leftrightarrow(\pi x=e)$, where
{\tt LeftN}, {\tt MiddleN}, and {\tt RightN} are the three nucleus predicates of
Section~1. Thus each nucleus is required, by definition, to
equal $\ker\pi$; the theorem that the three nuclei of a
$C$-loop coincide (Corollary~2.5 of \cite{pv}) is cited
literature and is not formalized, and the criterion neither
needs nor asserts it. The sufficiency direction constructs
$D=Q\times K:\mathrm{Type}\ (\max\ v\ u)$, matching the
quantifier. There is no finiteness assumption on $K$ or $Q$:
the swap involution and the coordinate functional are obtained
by extending $\Ftwo$-linearly independent sets (resp.\
a nonzero element of the image group) to bases, and the total
order on $Q$ used to orient blocks comes from well-ordering.

The proof is split into six modules: {\tt CLoop58CriterionCore}
(definitions, the image-group laws, the reduction of the
$C$-identity to the two binary identities I1/I2, flexibility
on fibers, and exclusion from the nuclei),
{\tt CLoop58CriterionAction} (necessity: the action $T_X$
descends to $\varphi$, and trivial action implies flexibility),
{\tt CLoop58CriterionLinear} (the swap involution by basis
extension and the character from a nontrivial image group),
{\tt CLoop58CriterionBlocks} (the global factor set {\tt blockF},
the identities I1/I2, partners for every nonidentity point),
{\tt CLoop58CriterionExtension} (the extension loop,
bijectivity, the $C$-identity, both nucleus inclusions, and
{\tt realized\_of\_hasCharacter}), and {\tt CLoop58Criterion}
(the assembly: {\tt hasCharacter\_of\_realized} and {\tt criterion}).
A seventh file, {\tt Proofs/Check/CLoop58Criterion.lean},
performs a non-vacuity wiring check on the instance
$K=Q=\Ftwo^2$ with $q\,x\,y=x+y$: it proves the
concrete hypotheses and supplies a character witness
({\tt f2\_hK}, {\tt f2\_steiner}, {\tt f2\_moreThanTwo},
{\tt f2\_hasCharacter}). Then {\tt f2\_realized} applies
{\tt Extension.realized\_of\_hasCharacter} to these data, whereas
{\tt f2\_target} directly specializes {\tt criterion}.
An independent rebuild of {\tt Proofs.Check.CLoop58Criterion} at the commit
above completes with {\tt Build completed successfully (3225
jobs)} and exit code $0$, and {\tt \#print axioms} reports
exactly {\tt [propext, Classical.choice, Quot.sound]} for each
of {\tt criterion}, {\tt hasCharacter\lb\_of\_realized},
{\tt Extension.\lb realized\lb \_of\_hasCharacter},
{\tt f2\_realized}, and {\tt f2\_target}.
No {\tt sorry}, {\tt admit},
{\tt native\_decide}, or custom axiom occurs in these files;
the Check file uses kernel {\tt decide} only for concrete premises
and witness checks. The general proof does not depend on this file. The
order-$32$ example of Section~4 is formalized separately in
{\tt Proofs/CLoop58Defs.lean}, {\tt Proofs/CLoop58Loop.lean},
{\tt Proofs/CLoop58Nuc.lean}, and in
{\tt Proofs/CLoop\_Problem58.lean}, by finite checks (kernel
{\tt decide}, no {\tt native\_decide}).

\section*{Acknowledgments}

The Lean~4 formalization was carried out with AI assistance;
every formalized claim above was checked by the Lean kernel.

\end{document}